\documentclass[11pt,oneside]{amsart}
\usepackage[a4paper,top=26mm,bottom=25mm,left=28mm,right=28mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Grantham's counting conjecture for a fixed polynomial and a sharper bound for Perrin signature I},
 pdfauthor={Daniele Cappello},
 pdfsubject={Frobenius pseudoprimes, local orders, Perrin signature I and formal verification in Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathcal P}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\gcmd}{\operatorname{gcmd}}
\newcommand{\Nm}{N_f}
\newcommand{\Fm}{N_f^{\mathrm{fac}}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\Q}{\mathbb Q}
\numberwithin{equation}{section}
\title[Grantham's counting conjecture for a fixed polynomial]{Grantham's counting conjecture\\for a fixed polynomial and a sharper bound\\for Perrin signature I}
\author{Daniele Cappello}
\dedicatory{With UNICO/NOUS, the research framework designed and directed by the author}
\date{Version 3, 21 December 2026}
\begin{document}
\begin{abstract}
For every fixed monic integral polynomial that is not a product of
cyclotomic polynomials, we prove the upper bound conjectured by Grantham
after Corollary~4.4 of \emph{Frobenius pseudoprimes}. It holds already for
odd composites passing the initial checks and factorization step. The proof
groups primes by the largest divisor of a local order not exceeding the prime.
For the Perrin cubic, a separate estimate for acceptable I-signatures
increases the coefficient in the logarithmic saving from \(1/2\) to \(2/3\).
For a fixed order \(d\) we count the cycling primes using a difference
of two Perrin numbers with indices at most \(\sqrt d\). Both counting
bounds and the local estimate are formalized in Lean.
\end{abstract}
\maketitle

\section{The counting problem}\label{sec:intro}

Fix a monic polynomial \(f\in\Z[T]\). Both counts below are over odd
composites \(1<n\le x\). Write \(\Nm(x)\) for the number passing Grantham's
Frobenius probable prime test for \(f\), and \(\Fm(x)\) for the number
passing just the initial checks and factorization step. Section~\ref{sec:test} specifies the test.

Theorem~4.3 of Grantham \cite{G} reduces a Frobenius pseudoprime to
a Fermat congruence in base \(f(0)\). For \(f(0)=\pm1\), this congruence
is automatic for odd \(n\). After Corollary~4.4, Grantham conjectures
that the counting bound also holds in this case for each fixed monic
squarefree polynomial that is not a product of cyclotomic polynomials. Our argument replaces the integer
base by the reduction of one algebraic number at each prime.
This is the upper-bound question, distinct from Conjecture~4.13 of \cite{G}.

All logarithms are natural. For \(x\) sufficiently large put
\[
 H=\log x,\qquad v=\log H,\qquad u=\log v,\qquad
 R_a(x)=x\exp\!\left(-\frac{H}{av}
                  \left(u+\frac{\log u}{3}\right)\right).
\]
Throughout the paper a product of cyclotomic polynomials may be empty
and may include repetitions.

\begin{theorem}[Fixed polynomial]\label{thm:main}
Let \(f\in\Z[T]\) be monic and not a product of cyclotomic polynomials.
There exists \(x_0(f)>1\) such that for every real \(x\ge x_0(f)\),
\begin{equation}\label{eq:main}
  \Nm(x)\ \le\ \Fm(x)\ \le\ R_2(x)\
     <\ x^{\,1-\frac{\log\log\log x}{2\log\log x}} .
\end{equation}
\end{theorem}

If \(f(0)\disc f=0\), the initial coprimality check excludes every
\(n>1\). This explains why the theorem need not separately assume that
\(f\) is squarefree. There is no squarefreeness restriction on \(n\).
The strict inequality in \eqref{eq:main} follows from \(\log u>0\)
for sufficiently large \(x\).

\begin{theorem}[Perrin signature I]\label{thm:perrin}
Let \(N_{\mathrm I}(x)\) count the odd composites at most \(x\) with
acceptable signature~I for \(T^3-T-1\), in the sense of
\cite[\S2]{G} specified in Section~\ref{sec:perrin}, without a
quadratic-form condition. Then \(N_{\mathrm I}(x)\le R_{3/2}(x)\)
for all sufficiently large \(x\).
\end{theorem}

The coefficient \(2/3\) multiplies the logarithmic saving in the
exponent. The bound is not \(O(x^{2/3})\). It does not decide whether
any such composite exists. Both theorems use the same counting
principle, with different bounds on the multiplicity of a local order.

\subsection{The threshold must be allowed to vary}
Grantham's Corollary~4.4 for \(|f(0)|\ne1\) permits a threshold
depending only on \(|f(0)|\). The quantifiers in Theorem~\ref{thm:main}
are instead \(\forall f\,\exists x_0(f)\,\forall x\ge x_0(f)\).
The distinction is necessary even for quadratics.

\begin{proposition}[Nonuniformity]\label{prop:nonuniform}
No threshold depending only on \(|f(0)|\) works in
\eqref{eq:main} for all the polynomials there with \(|f(0)|=1\),
even if only the outermost comparison is required.
\end{proposition}
\begin{proof}
For each integer \(Y\ge3\), take \(f_Y(T)=T^2-Y!T-1\).
It has distinct roots, one real root greater than one, and neither
\(1\) nor \(-1\) as a root, so it is irreducible and noncyclotomic.
For every odd composite \(n\le Y\) it reduces to \(T^2-1\), and
its discriminant reduces to \(4\). Since \(T^2-1\mid T^n-T\),
the blocks of Section~\ref{sec:test} are \(F_1=T^2-1\) and \(F_2=1\).
The Frobenius check is automatic and the Jacobi symbol is \(1\).
Thus all these composites pass. The odd multiples of \(3\) from
\(9\) to \(Y\) alone give \(Y/6+O(1)\) examples, whereas the right
side of \eqref{eq:main} is \(o(Y)\).
\end{proof}

\subsection{Relation to previous work}
We use the method of counting integers with prescribed orders
developed by Pomerance \cite{P}. For Lucas
pseudoprimes see Gordon and Pomerance \cite[Theorem~4]{GP}
and \cite{GPcorr}; Grantham states that the quadratic case of his
conjecture follows from their work. Their elliptic argument also
treats orders exceeding the modulus \cite[pp.~829--832]{GP}.
For higher-order recurrences, Gurak \cite[Corollaries~1 and~2]{Gu}
obtains a bound by reduction to an integer base when the constant
term is not a unit. Li and Pomerance \cite[Theorem~1]{LP} give a
uniform Fermat bound for bases \(2\le a\le x\).

The distinction between a fixed polynomial and an average over polynomials is
essential. Fiori and Shallue \cite{FS} estimate the average number of
quadratic witnesses giving a false positive. Gheisari \cite{H} treats
the cubic setting and Fiori and Gheisari \cite{FG} study arbitrary
degree. These estimates sum over varying witnesses for an input \(n\);
they do not directly give a bound for one specified \(f\) as \(n\) varies.

The proofs of \cite[Lemma~33, p.~509]{FS} and
\cite[\S4.4, Lemma~4.52, p.~86]{H} enlarge the summation range by
replacing \(p^j-1\mid D\) by \(p-1\mid D\), for \(j=2,3\) respectively.
Here we know only \(d_p\mid D\) and \(d_p\mid p^h-1\). For example,
\(T^3-T-1\) is irreducible modulo \(3\), and a root has order \(13\):
its norm is one and it is not one. Taking \(D=13\) gives \(2\nmid D\).
The maximal-divisor argument in Section~\ref{sec:euler} handles
this loss of information. In the works examined we found no previous proof
of the bound for all fixed monic squarefree polynomials that are not
products of cyclotomic polynomials. We welcome references to earlier results.

\section{The test and the local orders}\label{sec:test}
Let \(r=\deg f\), \(\Delta=\disc f\) and \(n>1\) be odd with
\(\gcd(n,f(0)\Delta)=1\). Work in \(A_n=(\Z/n\Z)[T]\).
Following \cite[\S3]{G}, write \(F=\gcmd(g_1,g_2)\) when \(F\) is
monic and
\[
             (g_1,g_2)=(F)\quad\text{as ideals of }A_n .
\]
This generator need not exist. If two monic generators generate
the same ideal, they divide one another; multiplication by a monic
polynomial preserves the expected degree of a nonzero product.
The two quotients are therefore constant and monicity forces equality.
This is an ideal-theoretic definition, not an assumption that every
intermediate leading coefficient in a division algorithm is invertible.

\subsection{Grantham's three steps}
Start with \(f_0=f\bmod n\). For \(1\le i\le r\) require
\[
 F_i=\gcmd(T^{n^i}-T,f_{i-1}),\qquad f_i=f_{i-1}/F_i.
\]
All generators must exist and \(f_r=1\). These divisions are exact:
the ideal equality implies \(F_i\mid f_{i-1}\), and the quotient by
a monic divisor is unique. In particular
\begin{equation}\label{eq:blocks}
 f_0=\prod_{i=1}^{r}F_i,\qquad F_i\mid T^{n^i}-T .
\end{equation}
This completes the factorization step. The Frobenius step requires
\(F_i\mid F_i(T^n)\) for \(2\le i\le r\). The Jacobi step requires
\[
 (-1)^S=\left(\frac{\Delta}{n}\right),\qquad
 S=\sum_{\substack{1\le i\le r\\2\mid i}}\frac{\deg F_i}{i}.
\]
A composite passing all three steps is a Frobenius pseudoprime for \(f\).

\begin{lemma}[Exact division]\label{lem:jacobi}
After the initial check and the factorization and Frobenius steps,
\(i\mid\deg F_i\) for each \(1\le i\le r\).
\end{lemma}
\begin{proof}
Fix a prime \(p\mid n\) and reduce into \(\overline{\F}_p\).
Monicity preserves the degrees. The reduction of \(f\) is separable:
the resultant identity for \(f,f'\) gives a B\'ezout combination
equal to \(\pm\Delta\), nonzero modulo \(p\). Hence the reduced
blocks have distinct roots and are pairwise coprime.

For \(i>1\), the map \(\beta\mapsto\beta^n\) preserves the roots of
\(F_i\), and \eqref{eq:blocks} gives return after \(i\) iterations.
If a root returned after \(j<i\), \(j\ge1\), it would annihilate both
\(T^{n^j}-T\) and \(f_{j-1}\), since \(F_i\mid f_j\mid f_{j-1}\).
The ideal equality would make it a root of \(F_j\) too, which is
impossible. The roots thus split into orbits of size \(i\).
The case \(i=1\) is immediate.
\end{proof}

\subsection{Two positive tests and a contrast}\label{sec:witness}
For \(f=T-2\), the composite \(341=11\cdot31\) passes: \(2^{10}\equiv1\)
modulo \(341\), so \(2^{341}\equiv2\), \(F_1=f_0\) and
\(\Delta=1\).

For a unit constant term, take \(g=T^2-3T+1\) and \(n=323=17\cdot19\).
In \(A_{323}/(g)\) write \(t=[T]\). The relation \(t^2=3t-1\)
gives \(t^9=2584t-987=-18\), whence \(t^{18}=1\) and
\(t^{323}=t^{-1}=3-t\). Substitution \(t\mapsto3-t\) is an involution,
so \(t^{323^2}=t\). The identity
\[
             194(3-2T)^2-776g=1\quad\text{in }A_{323}
\]
gives \(F_1=1\); then \(F_2=g\). Since \(g(3-T)=g(T)\) the Frobenius
step holds, and \((5/323)=-1=(-1)^{2/2}\).

For comparison, Grantham \cite[\S4, before Theorem~4.10]{G} shows
that \(323\) fails for \(q=T^2-T-1\), also of discriminant \(5\).
Modulo \((323,q)\), \(T^{323}=T-1\) and \(T^{323^2}=T\), so the
blocks are \(1,q\); the obstruction is \(q(T-1)=2-2T\ne0\).
The Jacobi equality holds but the Frobenius step fails.
Thus \(N_q(x)<N_q^{\mathrm{fac}}(x)\) for every \(x\ge323\).

\section{A counting theorem for local orders}\label{sec:master}
For \(b\ge1\) let \(\omega(b)\) count its distinct prime factors and
let \(r_h(b)\) count the solutions of \(z^h=1\bmod b\), including
\(r_h(1)=1\). We write \(\PP\) for a finite set of primes. The
uniformity in this set will allow us to choose it after fixing \(x\).

\begin{theorem}[Local orders]\label{thm:master}
Fix integers \(h\ge2,\ C\ge1\) and real numbers \(K\ge1\),
\(3/2\le a\le2\). Assign each \(p\in\PP\) one positive integer
\(d_p\mid p^h-1\). Suppose
\begin{align}
 \#\{p\in\PP:d_p=b\}&\le K C^{\omega(b)}b^{a-1}
       &&(b\ge1),\label{eq:mult}\\
 r_h(b)&\le C^{\omega(b)}
       &&\bigl(b\mid\lcm_{p\in\PP}d_p\bigr).\label{eq:roots}
\end{align}
For \(x\) sufficiently large in terms of \(h,C,K,a\) alone, at most
\(R_a(x)\) composite integers \(n\le x\) have every prime factor
in \(\PP\) and satisfy
\begin{equation}\label{eq:ord}
                      d_p\mid n^h-1\qquad (p\mid n).
\end{equation}
\end{theorem}

Every interval of \(b\) consecutive integers contains exactly
\(r_h(b)\) representatives solving the root congruence; the formal
argument needs only the upper bound. For the root bound alone we
may take \(C=h\) for odd \(b\) by cyclicity at odd prime powers and the Chinese remainder
theorem. For \eqref{eq:roots} with arbitrary \(b\), \(C=h^2\) suffices. Indeed, modulo
\(2^k\) squaring on the units has kernel of size at most four:
for \(k\ge2\), \((z-1)(z+1)\equiv0\) forces
\(z\equiv\pm1\bmod 2^{k-1}\); \(k=1\) is immediate.
Writing \(h=2^j m\) with \(m\) odd, the \(m\)-power map is injective
on this finite \(2\)-group, and \(j\) squarings give at most
\(4^j\le h^2\) preimages of one.

\subsection{Parameters}
We shall use the following notation throughout the proof:
\begin{equation}\label{eq:param}
 \eta=\frac{u+\frac12\log u}{v},\quad
 \delta=\frac{\eta}{a},\quad \tau=\eta+\frac1v,\quad
 B=x^\delta,\quad T=\frac{x}{B},\quad Z=\frac{x}{B^{2h+2}}.
\end{equation}
We take \(x>e\) and \(u\ge64\). Then \(v=e^u\ge u^2\),
\(H=e^v\ge v^2\), \(0<\delta\le u/v\), \(\delta^2\le1/v\) and
\(0<\tau\le1/2\). For example \(e^{t/2}\ge t^2\) for \(t\ge64\)
follows from \(e^{t/8}\ge t/8\) by taking fourth powers.

\section{The uniform Euler product}\label{sec:euler}

\begin{lemma}\label{lem:primes}
For \(1\le D\le x^h\),
\[
             \sum_{\ell\mid D}\ell^{-1+\tau}
             \le (72+3h)\frac v{\sqrt u},
\]
where \(\ell\) runs through primes.
\end{lemma}
\begin{proof}
Put \(V=\tau v=u+\frac12\log u+1\), \(t=\tau\log 2\) and
\(J=\lfloor v/\log 2\rfloor\). Chebyshev's bound
\(\sum_{\ell\le y}\log\ell\le y\log4\) gives at most \(4\cdot 2^j/j\)
primes in \([2^j,2^{j+1})\) for \(j\ge1\). The primes at most \(H\)
therefore contribute at most \(4\sum_{j=1}^J e^{jt}/j\).
Use
\[
 e^z\le e^{V/2}+(2z/V)e^z\quad(z\ge0),\qquad
 te^{jt}\le e^{(j+1)t}-e^{jt}.
\]
The former inequality follows by splitting at \(z=V/2\).
Summing and using \(1+\log J\le u+2\le2V\),
\(e^{V/2}\ge V^2\) and \((J+1)t\le V+\log2\), we obtain
\[
 4\sum_{j=1}^J\frac{e^{jt}}j
 \le 4 e^{V/2}(1+\log J)+\frac{8e^{(J+1)t}}{V}
 \le\frac{24e^V}{V}\le\frac{72v}{\sqrt u}.
\]
Here \(e^V=e\,v\sqrt u\). At most \(hH/v\) prime divisors of \(D\)
exceed \(H\), since their logarithms sum to at most \(\log D\).
Their contribution is at most \(he^V/v\le3h\sqrt u\le3hv/\sqrt u\).
\end{proof}

Define
\[
 M=4C(72+3h),\qquad A=K+2Ch+1,\qquad J_0=20A+3+M.
\]
By multiplicativity on coprime factors and Lemma~\ref{lem:primes},
\begin{equation}\label{eq:divisor}
 \sum_{b\mid D} C^{\omega(b)}b^{-1+\tau}
 \le \prod_{\ell\mid D}(1+4C\ell^{-1+\tau})
 \le \exp(Mv/\sqrt u).
\end{equation}
Indeed, with \(z=\ell^{-1+\tau}\le2^{-1/2}<3/4\), the local sum
at \(\ell^k\) is \(1+C(z+\cdots+z^k)\le1+4Cz\).
The factor \(C\) occurs only once, regardless of \(k\).

\begin{lemma}[Euler product]\label{lem:euler}
Let \(1\le D\le x^h\) and assume \(r_h(b)\le C^{\omega(b)}\)
for all \(b\mid D\). Let \(S\) be a finite set of primes with positive
orders \(d_p\mid\gcd(D,p^h-1)\) satisfying \eqref{eq:mult} on \(S\).
For every \(\varepsilon>0\),
\begin{equation}\label{eq:euler}
 E(S)=\prod_{p\in S}(1-p^{-1+\delta})^{-1}
     \le \exp(H^\varepsilon)
 \qquad\text{if}\qquad u\ge\max\{64,(J_0/\varepsilon)^2\}.
\end{equation}
\end{lemma}
\begin{proof}
For each \(p\in S\) select
\[
 b_p=\max\{e:e\mid d_p,\ e\le p\},\qquad S_b=\{p\in S:b_p=b\}.
\]
Thus \(b_p\mid D\). The choice \(b_p=d_p\) is not always possible.
For example \(13>3\) in the cubic example of Section~\ref{sec:intro}.

\smallskip
\noindent\textit{The jump in the divisor.}
If \(p\in S_b\) and \(d_p>b\), choose a prime \(\ell\mid d_p/b\).
Then \(b\ell\mid d_p\mid D\), \(p<b\ell\) by maximality, and
\(p^h\equiv1\bmod b\ell\). For each such \(\ell\), at most
\(C^{\omega(b\ell)}\le C^{\omega(b)+1}\) integers in \([0,b\ell)\)
can occur. The union is over primes with \(b\ell\mid D\);
it is not enough to require \(\ell\mid D\) when \(\ell\mid b\).
Since \(\omega(D)\le hH/\log2\le2hH\), adding the primes with
\(d_p=b\) gives
\begin{equation}\label{eq:fibre}
 |S_b|\le C^{\omega(b)}(Kb^{a-1}+2ChH)
       \le (K+2Ch)C^{\omega(b)}Y,\qquad Y=H^2 b^{a-1}.
\end{equation}

\smallskip
\noindent\textit{Two estimates at the same scale.}
For \(p\le bY\), group the primes by \(j=\lfloor p/b\rfloor\).
Since \(p\ge b\), \(1\le j\le\lfloor Y\rfloor\).
Each interval \([jb,(j+1)b)\) contains at most \(C^{\omega(b)}\)
possibilities. By the harmonic sum bound, their total weight is
\[
 \sum_{\substack{p\in S_b\\p\le bY}}p^{-1+\delta}
 \le C^{\omega(b)}b^{-1+\delta}Y^\delta(1+\log Y).
\]
Above \(bY\), multiply \eqref{eq:fibre} by \((bY)^{-1+\delta}\).
Using \(b^{-1+\delta}Y^\delta=H^{2\delta}b^{-1+\eta}\)
and \(1+\log Y\le1+2v+a\log b\), we have
\[
 \sum_{p\in S_b}p^{-1+\delta}
 \le A C^{\omega(b)}H^{2\delta}b^{-1+\eta}
              (1+2v+a\log b).
\]
As \(\log b\le v b^{1/v}\) and \(1\le v\), the last parenthesis is
at most \(5v b^{1/v}\). Summing over \(b\mid D\) now gives, by
\eqref{eq:divisor},
\[
               \sum_{p\in S}p^{-1+\delta}
 \le 5AvH^{2\delta}\exp(Mv/\sqrt u).
\]
For \(0\le z\le3/4\) we have
\((1-z)^{-1}\le1+4z\le e^{4z}\). It follows that
\(\log E(S)\le20AvH^{2\delta}\exp(Mv/\sqrt u)\).
The logarithm of this upper bound is at most
\[
 20A+u+2\delta v+Mv/\sqrt u
 \le (20A+3+M)v/\sqrt u\le\varepsilon v ,
\]
using \(\delta v\le u\) and \(u\le v/\sqrt u\). This proves
\eqref{eq:euler}, including the empty product.
\end{proof}

\section{Counting the composites}\label{sec:cover}
We prove Theorem~\ref{thm:master}. Take \(\varepsilon=1/2\) in
Lemma~\ref{lem:euler}. Set
\[
 c=\max(1,2h\log C),\qquad W=\exp(cH/v),\qquad T=x/B .
\]
In addition to the Euler threshold, impose
\begin{equation}\label{eq:threshold}
        \log u\ge12(K+6+4c+2h).
\end{equation}
All these requirements are independent of \(\PP\) and its assigned
orders.

\subsection{Two uses of the same majorant}
For \(1\le D\le x^h\),
\begin{equation}\label{eq:omega}
       C^{\omega(D)}\le W .
\end{equation}
Indeed, if \(k=\omega(D)>0\) then \(k!\le D\) and
\(k^k/k!\le e^k\). Write \(L=\log(x^h)\), \(\lambda=\log L\ge6\).
Then \(k(\log k-1)\le L\), whereas \(t_0=2L/\lambda\) satisfies
\(t_0(\log t_0-1)\ge L\): use
\(\log\lambda\le\lambda/4+2\log2-1\).
Consequently \(k\le t_0\le 2hH/v\), proving \eqref{eq:omega}.
Also \(v^2\le H\), so \(\exp(\sqrt H)\le W\).
If \(D\) divides \(\lcm_{p\in\PP}d_p\) and \(D\le x^h\), set
\(S_D=\{p\in\PP:d_p\mid D\}\). By \eqref{eq:roots} and
Lemma~\ref{lem:euler}, \(E(S_D)\le W\).
For any finite set \(\mathcal M\) of positive integers at least \(Z\)
with all prime factors in \(S_D\), Rankin's inequality gives
\begin{equation}\label{eq:rankin}
 \sum_{m\in\mathcal M}\frac1m
 \le Z^{-\delta}\sum_{m\in\mathcal M}m^{-1+\delta}
 \le Z^{-\delta}E(S_D)\le Z^{-\delta}W .
\end{equation}
The finite Euler product allows all nonnegative prime exponents.

\subsection{The fibre over a divisor}
Let \(\mathcal N\) be any finite set of candidates in the theorem.
For any \(m\) dividing an element of \(\mathcal N\), put
\[
  D_m=\lcm_{p\mid m}d_p,\qquad
  \mathcal N_m=\{n\in\mathcal N:m\mid n\},\qquad D_1=1.
\]
Then \(D_m\mid n^h-1\) for each \(n\in\mathcal N_m\), whence
\(D_m\le x^h\) and \(\gcd(m,D_m)=1\). We need no such size bound for the global lcm.
For \(n=mk\), the pair
\((\lfloor k/D_m\rfloor,\ n\bmod D_m)\) determines \(n\), since the
residue determines \(k\bmod D_m\). There are at most \(1+x/(mD_m)\)
choices for the quotient and \(r_h(D_m)\) for the residue. Thus
\begin{equation}\label{eq:fib}
                  |\mathcal N_m|\le (1+x/(mD_m))W .
\end{equation}
This also holds for \(D_m=1\); we need not assume \(\gcd(m,k)=1\).

\subsection{Covering argument}
Count \(n\le T\) at cost at most \(T\). For the remaining \(n\)
apply the following cases in order. Within a case we may count one
integer several times.

\smallskip
\noindent\textit{A. A divisor with a large common order.}
Suppose some \(m\mid n\) has \(m\le T\) and \(D_m\ge B\).
By \eqref{eq:fib}, \(|\mathcal N_m|\le2TW/m\). Summing over the
possible \(m\le T\) costs at most
\begin{equation}\label{eq:a}
                             2TW(1+H).
\end{equation}

\noindent\textit{B. A large divisor with a small common order.}
Suppose some \(m\mid n\) has \(Z\le m\le T\) and \(D_m\le B\).
Then \(mD_m\le x\), so the fibre has size at most \(2xW/(mD_m)\).
Group the divisors by \(D=D_m\). In each group the \(m\)'s have prime
support in \(S_D\). Applying \eqref{eq:rankin} within each group
and summing \(1/D\) over \(D\le B\le x\) costs at most
\begin{equation}\label{eq:b}
                         2xW^2 Z^{-\delta}(1+H).
\end{equation}

\noindent\textit{C. The remaining cofactors.}
Let \(m\) be the largest divisor of \(n\) not exceeding \(T\).
Since \(1\le T<n\), such \(m\) exists and \(n/m>1\).
Outside A and B, \(D_m<B\) and \(m<Z\). Choose a prime
\(\ell\mid n/m\). The divisor \(m\ell\) exceeds \(T\), even if
\(\ell\mid m\). Hence
\[
             \ell>T/m>T/Z=B^{2h+1}.
\]
We claim \(d_\ell\le B^h\). If \(\ell\le T\), exclusion of A
applied to the divisor \(\ell\) gives \(d_\ell<B\).
If \(\ell>T\), write \(n=k\ell\), where \(2\le k<B\) by compositeness.
Since \(d_\ell\) divides both \(\ell^h-1\) and \(n^h-1\),
it divides \(k^h-1>0\). This proves the claim.

For \(Y=B^h\), equations \eqref{eq:mult} and \eqref{eq:omega} bound the
number of possible primes by
\[
  \sum_{1\le b\le Y} KW b^{a-1}\le KWY^2 ,
\]
using \(a\le2\) and \(Y\le x^h\). Each has at most \(x/B^{2h+1}\)
multiples up to \(x\), for a total of at most
\begin{equation}\label{eq:c}
                                 KWT .
\end{equation}

\subsection{Absorbing the losses}
By \eqref{eq:param},
\[
 BZ^{-\delta}=\exp((2h+2)\delta^2H)
 \le \exp((2h+2)H/v)=:Q_*.
\]
We also have \(1+H\le W^2\), since \(W\ge\exp(\sqrt H)\ge1+\sqrt H\).
Adding \(T\) and \eqref{eq:a}--\eqref{eq:c}, and using
\(K+5\le\exp((K+4)H/v)\), we obtain
\begin{align*}
 |\mathcal N|
 &\le T\bigl(1+2W(1+H)+2W^2(1+H)BZ^{-\delta}+KW\bigr)\\
 &\le T(K+5)W^4Q_*
 \le \frac{x}{B}\exp\left((K+6+4c+2h)\frac Hv\right).
\end{align*}
Since \(a\le2\), condition \eqref{eq:threshold} bounds the exponent
in the last expression by \(H\log u/(6av)\).
Combining this upper bound with \(-\log B\) gives
\[
 -\delta H+\frac{H\log u}{6av}
 =-\frac{H}{av}\left(u+\frac{\log u}{3}\right)
 =\log\!\left(\frac{R_a(x)}x\right).
\]
This proves Theorem~\ref{thm:master}.\hfill\(\square\)

Both estimates hold when
\[
 u\ \ge\ \max\{64,\ 4J_0^2,\ \exp(12(K+6+4c+2h))\},\qquad x>e.
\]
This sufficient threshold combines the Euler and counting estimates.
It is not a practical cutoff for a finite search.

\section{From factorization to the fixed-polynomial bound}\label{sec:application}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume \(f(0)\ne0\), since the other case is immediate.
There is a complex root \(\alpha\) of \(f\) which is not a root of
unity. Otherwise a root of order \(j\) would give a monic factor
\(\Phi_j\), its minimal polynomial; removing this factor and
inducting on the degree would express \(f\) as a product of
cyclotomic polynomials. Let \(g\in\Z[T]\) be the monic minimal
polynomial of \(\alpha\), of degree \(m\ge1\). Since \(g\mid f\),
for every \(p\nmid f(0)\) we may choose a root \(\beta_p\) of
\(\bar g\) in \(\overline{\F}_p\); this root is nonzero.
Fix these choices independently of \(n\), and put
\[
             d_p=\ord(\beta_p),\qquad h=2\,r!,\qquad C=h^2 .
\]
The Frobenius orbit of \(\beta_p\) lies in the roots of \(\bar f\)
and has length at most \(r\); hence \(d_p\mid p^h-1\).
If \(n\) passes the initial and factorization checks and \(p\mid n\),
then \(p\nmid f(0)\). Reducing \eqref{eq:blocks} modulo \(p\)
and evaluating at \(\beta_p\), we find some \(1\le i\le r\)
with \(\beta_p^{n^i}=\beta_p\). As \(i\mid h\), this implies
\(d_p\mid n^h-1\). This argument does not identify the \(n\)-power
map with a power of the local Frobenius.

For \(b\ge1\) set
\[
                        N_b=\Res(g,T^b-1)\in\Z .
\]
If \(d_p=b\), then both polynomials vanish at \(\beta_p\).
Evaluating the resultant's B\'ezout identity in characteristic \(p\)
gives \(p\mid N_b\). The converse is not required. The integer is nonzero:
a common complex root would have minimal polynomial \(g\) over
\(\Q\), forcing \(g\mid T^b-1\) and \(\alpha^b=1\).

Let \(R\ge1\) be a Cauchy bound for the complex roots of \(g\);
for example one may take \(1+\max_{0\le j<m}|[T^j]g|\).
Using the product over pairs of roots with multiplicities gives
\[
  1\le |N_b|
   =\prod_{g(\gamma)=0}\ \prod_{\xi^b=1}|\gamma-\xi|
   \le(R+1)^{mb}.
\]
Thus the number of primes with this assigned order is at most
\[
       \omega(|N_b|)\le\frac{\log |N_b|}{\log 2}
       \le b\,m\,\frac{\log(R+1)}{\log 2}.
\]
Take \(K=\max\{1,m\log(R+1)/\log2\}\) and \(a=2\).
Theorem~\ref{thm:master} now applies to the union of the prime
supports of all the candidates up to \(x\), using \eqref{eq:roots}
with \(C=h^2\). The threshold is independent of this union.
This proves the bound for \(\Fm(x)\) and hence \eqref{eq:main}.
\end{proof}

\section{Perrin signature I}\label{sec:perrin}
For the rest of this section \(f=T^3-T-1\), of discriminant \(-23\).
Write \(P(0)=3,\ P(1)=0,\ P(2)=2\) and \(P(k+3)=P(k+1)+P(k)\).
For negative indices write \(P(-k)=Q(k)\) for \(k\ge0\), where
\[
 Q(0)=3,\quad Q(1)=-1,\quad Q(2)=1,\qquad
 Q(k+3)=Q(k)-Q(k+2).
\]
We use the signature convention of Grantham \cite[\S2]{G};
see also Adams and Shanks \cite{AS} and Adams \cite{Ad}.
An odd composite \(n\) has acceptable signature~I here if
\(\bigl(\frac{-23}{n}\bigr)=1\) and there exist integers \(D,D'\)
such that, modulo \(n\),
\begin{align}
 (Q(n+1),Q(n),Q(n-1),P(n-1),P(n),P(n+1))
 &\equiv (0,-1,D',D,0,-1),\label{eq:sig}\\
 D+D'&\equiv-3,\qquad (D'-D)^2\equiv-23.\notag
\end{align}
We impose no additional condition involving quadratic forms.
The upper bound therefore also applies if that condition is imposed.
For computational work on Q- and I-signatures see Arno \cite{Ar}.
Grantham \cite{G10} proved that the broader class of Perrin
pseudoprimes is infinite. This does not imply the existence of
a composite with signature~I.

\subsection{From the signature to a cycle}
Fix \(p\mid n\). The Jacobi condition gives \(p\ne23\), so over
\(\overline{\F}_p\) there are three distinct roots \(x_1,x_2,x_3\)
with product \(1\), sum \(0\) and pairwise product sum \(-1\).
By the defining recurrences, \(P(k)\) is their \(k\)-th power sum
and \(Q(k)\) is the corresponding sum of powers of the inverses.
Indeed, the inverses are the three pairwise products and satisfy
\(T^3+T^2-1=0\).

Set \(y_j=x_j^n\). The congruences \(P(n)=0,\ Q(n)=-1\)
in characteristic \(p\), together with \(\prod y_j=1\), show
that the \(y_j\) have the same three elementary symmetric functions
as the \(x_j\). Hence they permute the roots. Expanding the product,
\begin{equation}\label{eq:derangement}
 \prod_{j=1}^3(y_j-x_j)
 =\sum_{j=1}^3 y_j/x_j-\sum_{j=1}^3 x_j/y_j
 =P(n-1)-Q(n-1)=D-D'.
\end{equation}
Its square is \(-23\ne0\) in the field. Thus no root is fixed, so
the action is a three-cycle. Its orientation may differ between
primes. Only this implication, not a converse at prime powers, is
used below.

\subsection{An order independent of the witness}
For a prime admitting such a cycle, define \(d_p\) to be the least
positive \(m\) satisfying
\[
             P(m+j)\equiv P(j)\pmod p,\qquad 0\le j\le2 .
\]
This is the common multiplicative order of all three roots.
In fact they are successively powers of one another, so have equal
finite order. The three congruences are automatic at that order.
Conversely, if \(\Delta_j=P(m+j)-P(j)\), then
\[
 \Delta_2-(x_2+x_3)\Delta_1+x_2x_3\Delta_0
 =(x_1-x_2)(x_1-x_3)(x_1^m-1).
\]
Distinctness gives \(x_1^m=1\), and similarly for the other two.
In particular \(d_p\) does not depend on which candidate \(n\)
exhibits the cycle.

Frobenius commutes with the cycle, so on this three-element set it
is a power of the cycle. This gives \(d_p\mid p^3-1\).
The product of the three roots gives \(x_1^{1+n+n^2}=1\).
Consequently
\begin{equation}\label{eq:phi}
              d_p\mid n^2+n+1,\qquad d_p\mid n^3-1,
              \qquad d_p\text{ is odd}.
\end{equation}

\subsection{The primes of one exact order}
Let \(\mathcal P_d\) consist of all primes \(p\) for which the three roots of
\(T^3-T-1\) in \(\overline{\F}_p\) are distinct, have common multiplicative
order exactly \(d\), and are permuted in a three-cycle by \(t\mapsto t^w\)
for some positive integer \(w\). The exponent may vary with \(p\).
We do not require a composite witness. Write
\[
 s=\lfloor\sqrt d\rfloor,\qquad
 r(d)=\#\{\ell:\ell\text{ prime},\ \ell\mid d,\ \ell\equiv1\pmod3\}.
\]

\begin{lemma}[Exact-order bound]\label{lem:sharp}
For each \(d\ge1\) the set \(\mathcal P_d\) is finite. If it is nonempty,
then \(d\ge7\), \(r(d)\ge1\), and
\begin{equation}\label{eq:sharp}
       \#\mathcal P_d\le 2^{r(d)-1}\frac{s\log 2}{\log s}.
\end{equation}
Moreover \(\mathcal P_{91}=\varnothing\), whereas \(3\in\mathcal P_{13}\).
\end{lemma}

\begin{proof}
\emph{Counting orientations.}
Assume \(\mathcal P_d\ne\varnothing\). As in \eqref{eq:phi}, every exponent
inducing a cycle belongs modulo \(d\) to
\[
   W_d=\{w\bmod d:w^2+w+1\equiv0\pmod d\}.
\]
There is no root modulo \(2\). The sole root modulo \(3\) is \(1\), and
\((1+3t)^2+(1+3t)+1\equiv3\bmod9\). At every other prime divisor
\(\ell\) of \(d\), a root has order three, so \(\ell\equiv1\bmod3\).
There are at most two roots modulo \(\ell\), each with at most one lift
to any given power of \(\ell\): the derivative \(2w+1\) cannot vanish
at a root since the discriminant is \(-3\).
The Chinese remainder theorem gives \(\#W_d\le2^{r(d)}\).

Each prime in the fibre contributes at least two distinct residues to
\(W_d\): \(w\) and \(w^2\) act by opposite cycles. Thus \(r(d)\ge1\)
and \(d\ge7\). Also \(p\ge s\). Indeed, Frobenius either fixes the
roots, so that \(d\mid p-1\), or cycles them, in which case the product
of the conjugates gives \(d\mid p^2+p+1\). If \(p<s\), both positive
integers would be smaller than \(d\).

\smallskip
\noindent\emph{Short indices.}
Fix \(w\in W_d\). Two of the \((s+1)^2>d\) pairs in
\(\{0,\ldots,s\}^2\) have the same image under \((i,j)\mapsto i+jw\bmod d\).
Subtracting and changing sign if necessary gives
\[
  0\le b\le s,\quad |c|\le s,\quad (b,c)\ne(0,0),\qquad b+cw\equiv0\pmod d .
\]
Since \(w\) and \(1+w\equiv-w^2\bmod d\) are units and \(s<d\), neither
coordinate vanishes and \(b\ne c\). Multiplying by \(b+cw^2\) gives
\(d\mid b^2-bc+c^2\). If \(c>0\), this positive form is strictly less
than \(\max(b,c)^2\le d\), a contradiction. Thus \(A=b,\ B=-c\)
lie between \(1\) and \(s\) and \(A\equiv Bw\bmod d\).

If \(A=B\), multiplication of \(A(1-w)\) by \(2+w\) gives
\(d\mid3A\). This is impossible for \(d>9\) by size and for the only
remaining possibility \(d=7\) since \(A\le2\). Hence \(A\ne B\).
Now \(A^2+AB+B^2\) is a positive multiple of \(d\) strictly below
\(3d\). It cannot be \(2d\): if even, both indices are even, giving
a multiple of four, whereas \(d\) is odd. We have proved
\begin{equation}\label{eq:norm}
                 A^2+AB+B^2=d,\qquad A\equiv Bw\pmod d .
\end{equation}

\smallskip
\noindent\emph{One certificate per residue.}
For each prime on which \(w\) acts cyclically, the sum of powers of the
roots is unchanged by that cycle. Thus for every \(m\ge1\),
\[
             P(mA)\equiv P(mBw)\equiv P(mB)\pmod p .
\]
For \(d=91\), the only unordered positive pairs satisfying
the norm identity in \eqref{eq:norm} are \(\{1,9\}\) and \(\{5,6\}\):
the smaller index \(a\) is at most five, and \(364-3a^2\) must be a
square. The first pair gives \(p\mid P(9)-P(1)=12\); for the second
take \(m=2\), giving \(p\mid P(12)-P(10)=12\). Both contradict
\(p\ge9\). At the other extreme the cubic is irreducible modulo
\(3\); Frobenius cycles the roots, whose common order divides the
prime \(13\) and exceeds one. Thus \(3\in\mathcal P_{13}\).

For distinct positive indices, equality of the two Perrin numbers
occurs only for \(\{2,4\}\) and \(\{5,6\}\). Indeed, the terms through
index six are \(3,0,2,3,2,5,5\), and the recurrence gives
\(P(j+1)-P(j)=P(j-4)>0\) for \(j\ge6\).
The two pairs give \(d=28\) or \(91\), both excluded. Thus each
residue supporting a cycle gives a single nonzero integer
\(P(A)-P(B)\). Its absolute value is at most \(2^s\), since
\(0\le P(k)\le2^k\) for \(k\ge1\) by induction.

All the primes supporting this residue divide that integer, so there
are finitely many of them. If there are \(t\), their product is at
least \(s^t\) and at most \(2^s\). Summing over residues, and counting
each prime at least twice, yields
\(2\#\mathcal P_d\log s\le 2^{r(d)}s\log2\), as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perrin}]
Let \(\PP\) be the union of the prime supports of the candidates up to \(x\).
Since \(s\ge2\) for each nonempty fibre and \(r(d)\le\omega(d)\),
Lemma~\ref{lem:sharp} gives
\[
    \#\{p\in\PP:d_p=d\}\le\#\mathcal P_d\le3^{\omega(d)}\sqrt d .
\]
All orders are odd. Thus the odd-modulus bound for \eqref{eq:roots}
applies, independently of our count of orientations. By \eqref{eq:phi}
we may apply Theorem~\ref{thm:master} with \((h,C,K,a)=(3,3,1,3/2)\).
The improvement from \(K=17\) in the earlier proof to \(K=1\)
does not change the coefficient \(2/3\) in the exponent.
\end{proof}
\section{Formal statements and scope}\label{sec:lean}
The original development used Lean 4.32.0-rc1. This revision uses Lean
4.37.0 and Mathlib revision \lean{b19a33db}. The 43 original modules
and their root import are supplemented by nine modules for the sharper
local estimate, a statement file and a solution file. The two latter
files are built separately. The statement file imports only Mathlib;
the proofs do not import the statement file.

The namespace is \lean{GranthamPerrinAudit}. The declaration
\lean{exactPrimes} specifies three distinct roots in a field of
characteristic \(p\), a cycling power and exact order \(d\) for each
root. The equivalence with the intrinsic trace order is proved by
\lean{PerrinI.Sharp.mem_exact}. The logical content of the six
targets is as follows.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Mathematical content\\
\midrule
\lean{fixed_polynomial} & Theorem~\ref{thm:main}, including the reduced test\\
\lean{perrin_signature_I} & Theorem~\ref{thm:perrin} via \lean{SharpApply}\\
\lean{sharp_count} & Finiteness and \eqref{eq:sharp}\\
\lean{excluded_91} & \(\mathcal P_{91}=\varnothing\)\\
\lean{positive_13} & \(3\in\mathcal P_{13}\)\\
\lean{constant_one} & Multiplicity bound \(3^{\omega(d)}\sqrt d\)\\
\bottomrule
\end{tabular}
\end{center}

For the global signature bound we quantify over every finite set of
eligible integers at most \(x\); taking all of them gives the counting
function. The local bound asserts finiteness explicitly. In the formal
statement subtraction in \(r(d)-1\) is natural subtraction. For a
nonempty fibre we first prove \(r(d)\ge1\) and \(\log s>0\).

On 21 December 2026 a local, sandboxed Linux ARM64 run of Lake
Comparator in paranoid mode accepted all six targets. The comparison
of statements, the axiom check and all six kernel checks succeeded.
The only permitted axioms were \lean{propext}, \lean{Quot.sound}
and \lean{Classical.choice}. These are checks of the same proofs.
The nonuniformity argument in Proposition~\ref{prop:nonuniform} and
the Fibonacci comparison in Section~\ref{sec:witness} are on paper.
Formal verification does not establish historical priority or replace
review of the mathematical definitions.

\section*{Research methodology and AI contributions}
Daniele Cappello conceived and directed this project and designed
UNICO/NOUS, the framework used to conduct the research. He defined
the objectives, proposed lines of inquiry, coordinated the AI systems
and required repeated attempts to refute the arguments.
AI systems from Anthropic and OpenAI contributed a key mathematical
approach, developed substantial parts of the arguments, wrote Lean proofs
and assisted with drafting and checking the manuscript. OpenAI Codex
prepared the Lean 4.37.0 port and audit interfaces, developed the sharper
local bound and its formalization, and ran the local checks. Claude also
examined the new argument independently. The author takes responsibility
for the manuscript.

\end{document}